\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.055in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{21,72,90}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={A product basis for multiple q-zeta values in odd weight and depth two},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Zq}{\mathcal Z_q}
\newcommand{\rr}{\boldsymbol r}
\newcommand{\bb}{\boldsymbol b}
\newcommand{\ee}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\F}{\mathcal F}
\newcommand{\W}{\mathcal W}
\newcommand{\D}{\mathcal D}
\newcommand{\G}{\mathcal G}
\newcommand{\PP}{\mathcal P}
\newcommand{\BV}[1]{\lVert #1\rVert_{\mathrm{BV}}}
\newcommand{\fall}[2]{(#1)_{\underline{#2}}}
\newcommand{\dilog}{\operatorname{Li}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\sym}{\mathrm{sym}}
\newcommand{\bigB}{B_{\rr,\bb}}
\newcommand{\deltao}[1]{\mathbf 1_{\{#1=0\}}}
\newcommand{\Fc}[2]{\F_{#1,#2}^{\C}}
\newcommand{\half}{\tfrac12}
\allowdisplaybreaks[1]
\dedicatory{\upshape This is the thirtieth paper in the series \emph{Complex Geometry of Integers}.}
\title[Odd weights in depth two for multiple $q$-zeta values]
{A product basis for multiple $q$-zeta values\\ in odd weight and depth two}
\author{Rui Hao}
\date{}
\begin{document}
\begin{abstract}
We construct a basis of products of depth-one series for the
odd-weight depth-two quotient of the Bachmann--K\"uhn algebra of
multiple $q$-zeta values. Its dimension in weight $2m+1$ is
$\binom{m+2}{3}$ for every $m\geq1$, as predicted by
Bachmann and K\"uhn. We prove independence for the actual power series
by approaching roots of unity of growing order $c$ at radial scale
$c^{-2}$. Normalization removes lower weights and recovers depth-one
series at a real argument up to additive constants and a vanishing
error. We separate the products by high asymptotic coefficients.
An estimate for ordered double sums also proves compatibility of the
weight and depth filtrations through depth two in every weight.
\end{abstract}
\maketitle

\section{The product basis}\label{sec:intro}

For integers $s\geq1$ and $|q|<1$ put
\[
 Z_s(q)=\sum_{n\geq1}\sigma_{s-1}(n)q^n,\qquad
 \sigma_a(n)=\sum_{v\mid n}v^a,\qquad
 \theta=q\frac{\dd}{\dd q}.
\]
The label $\theta^rZ_s$ has depth one and weight $s+2r$ for $r\geq0$.
For $d\geq1$ and $\rr,\bb\in\Z_{\geq0}^d$ define
\begin{equation}\label{eq:bracket}
 \bigB(q)=
 \sum_{\substack{u_1>\cdots>u_d>0\\v_1,\ldots,v_d>0}}
 \left(\prod_{i=1}^{d} u_i^{r_i}v_i^{b_i}\right)
 q^{u_1v_1+\cdots+u_dv_d},
 \qquad w=d+\sum_{i=1}^d(r_i+b_i).
\end{equation}
Here the $u_i,v_i$ are positive integers. The label has depth $d$
and weight $w$, and the empty label gives $1$ in weight and depth zero.
Equation~\eqref{eq:bracket} is the bi-bracket of \cite[eq.~(1.2)]{BK}
with $s_i=b_i+1$, multiplied by $\prod_i r_i!b_i!$. We identify
these absolutely convergent series with their expansions in $\Q[[q]]$.

Let $\Zq$ be their rational span, which agrees with the algebra in
\cite[Thm.~2.3(i)]{BK}. Write $\W_k$ for the span with $w\leq k$, $\D_d$
for the span with depth at most $d$, and $\F_{k,d}$ for the span with
both bounds imposed on the same labels. A negative bound gives zero.
Set
\begin{equation}\label{eq:quot}
 \G_{k,d}=\frac{\F_{k,d}}{\F_{k-1,d}+\F_{k,d-1}} .
\end{equation}
A superscript $\C$ denotes complex span.

\begin{theorem}\label{th:basis}
For $k=2m+1$ with $m\geq1$, the classes of the products
\begin{equation}\label{eq:labels}
 \PP_k=\left\{
  (\theta^r Z_{2j+1})(\theta^a Z_{2b})\ \middle|\
  j,r,a\geq0,\ b\geq1,\ j+r+a+b=m
 \right\}
\end{equation}
form a $\Q$-basis of $\G_{k,2}$. They are independent over $\C$
modulo $\W_{k-1}^{\C}+\Fc{k}{1}$. Thus
\begin{equation}\label{eq:dimension}
 \dim_{\Q}\G_{2m+1,2}=\binom{m+2}{3},
 \qquad
 \sum_{m\geq1}(\dim_{\Q}\G_{2m+1,2})x^{2m+1}
     =\frac{x^3}{(1-x^2)^4}.
\end{equation}
\end{theorem}

The independence assertion allows lower-weight terms of arbitrary depth. In weight five the four basis representatives are
\[
 Z_1 Z_4,\qquad Z_1(\theta Z_2),\qquad
 Z_3 Z_2,\qquad (\theta Z_1)Z_2.
\]
The weight-one series $Z_1$ is essential. Its expansion at $q=1$
has a logarithmic term, which requires care in the independence argument.

\begin{theorem}\label{th:compat}
For every $k\geq0$ and $d\in\{1,2\}$ one has
\begin{equation}\label{eq:compat}
 \W_k\cap\D_d=\F_{k,d}.
\end{equation}
\end{theorem}

It follows that for $d=1,2$ we have
\[
 \gr^{W,D}_{k,d}\Zq
 :=\frac{\W_k\cap\D_d}
 {(\W_{k-1}\cap\D_d)+(\W_k\cap\D_{d-1})}
 =\G_{k,d}.
\]
Indeed, $\W_k\cap\D_0=\F_{k,0}=\Q$ for $k\geq0$.
One can also first take $\D_d$ and then span the bi-brackets of
weight at most $k$ whose values lie in $\D_d$, as in
\cite[\S2.2]{BK}. The resulting space contains $\F_{k,d}$ and is
contained in $\W_k\cap\D_d$. Theorem~\ref{th:compat} identifies
all three spaces.

\subsection{Comparison with the dimension conjecture}
In the notation of \cite[Conj.~1.3(ii)]{BK} the coefficient of $y^2$
in the conjectured generating series is
\[
 a_1(x)^2-a_2(x)+D(x)E_2(x)a_1(x)+D(x)S(x).
\]
Here $a_1=x/(1-x^2)^2$, $D=1/(1-x^2)$ and
$E_2=x^2/(1-x^2)$. The series $a_2$ and $S$ have only even powers.
The odd part is therefore $D E_2 a_1=x^3/(1-x^2)^4$.
Together the two theorems give exactly this part of the conjecture.
The dimension in even weight at depth two and the higher-depth
coefficients are outside our result.

\subsection{Previous work and method}
Bachmann's partition relation \cite[Thm.~2.3 and Cor.~2.5]{Bac}
gives a second product expansion for bi-brackets.
Vleeshouwers \cite[Thm.~5.3 and eqs.~(17)--(18)]{Vle}
proved that odd-weight bi-brackets of length two belong to the
algebra of mono-brackets. We give a short version of the parity
calculation which keeps track of the weight and depth of every term.
It yields the upper bound in \eqref{eq:dimension}.

For the lower bound one must control relations involving ordered sums of
lower weight. We use the points
\begin{equation}\label{eq:path}
 q_c(t)=\exp(2\pi\ii/c-t/c^2),\qquad Q=\ee^{-t},\qquad t>0 .
\end{equation}
Here $c$ is a positive integer. The coordinate occurs in \cite[eq.~(1.3)]{Hao} with $a=1$ and
$z=t/(4\pi^2)$. For expansions of Lambert series at a fixed root of
unity see also \cite[\S\S2.1, 2.4]{DK}. Here we hold $t$ fixed and
let the order $c$ tend to infinity.

The scale in \eqref{eq:path} has a geometric explanation. Write
$\tau_c=1/c+\ii t/(2\pi c^2)$ so that $q_c(t)=\exp(2\pi\ii\tau_c)$.
The map $\gamma_c(\tau)=c-1/\tau$ is induced by
$\left(\begin{smallmatrix}c&-1\\1&0\end{smallmatrix}\right)\in
\mathrm{SL}_2(\Z)$. It takes $1/c$ to zero and satisfies
\[
 \gamma_c(\tau_c)=\frac{\ii t/(2\pi)}{1+\ii t/(2\pi c)}
       \longrightarrow \frac{\ii t}{2\pi},\qquad
 \exp(2\pi\ii\gamma_c(\tau_c))\longrightarrow Q.
\]
Thus the limiting point lies inside the disc. This calculation suggests
the argument $Q$ at which the depth-one series reappears. To prove
recovery without assuming modularity, we use the Hurwitz zeta
decomposition of the Estermann function \cite[Lemma~2]{Bet}.

To detect relations modulo depth one, we compare high asymptotic
coefficients obtained by Mellin inversion,
using a two-prime test as in \cite[\S7, before Cor.~7.5]{Xing} and
\cite[Lemma~2.2]{Hao}. The two primes separate the pairs of
shifted zeta factors. The degrees of the remaining falling factorials
then distinguish the derivative orders.

Sections~\ref{sec:span}--\ref{sec:separate} prove
Theorem~\ref{th:basis}. Theorem~\ref{th:compat} requires an additional
estimate. Sections~\ref{sec:blocks}--\ref{sec:descend} show that the
normalized value along \eqref{eq:path} recovers an ordered double sum up to
terms of depth at most one. The order restriction within a single period
produces a logarithmic correction, which we calculate by finite partial
fractions.

\section{Partition conjugation and the upper bound}\label{sec:span}

Interchanging the two summation variables gives
\begin{equation}\label{eq:one}
 B_{r,b}=B_{b,r}=\theta^{\min(r,b)} Z_{|r-b|+1}
 \qquad(r,b\geq0).
\end{equation}
In a product of two depth-one series of total weight $k$, the part
with $u_1=u_2=u$ has the form
\[
 \sum_{u,n\geq1} u^{r_1+r_2}q^{un}
       \sum_{v=1}^{n-1}v^{b_1}(n-v)^{b_2}.
\]
The inner sum is a rational polynomial in $n$ of degree at most
$b_1+b_2+1$, by the power sum formula. The diagonal therefore lies
in $\F_{k,1}$. The two open regions $u_1>u_2$ and $u_2>u_1$ give
depth-two terms of weight $k$.

\begin{proposition}\label{prop:span}
For odd $k\geq3$,
\[
 \F_{k,2}=\F_{k-1,2}+\F_{k,1}+\Span_{\Q}\PP_k .
\]
\end{proposition}

\begin{proof}
Let $G$ be the homogeneous component of total degree $k-2$ in
\[
 \sum_{\substack{u_1>u_2>0\\v_1,v_2>0}}
 q^{u_1v_1+u_2v_2}
 \exp(v_1X_1+v_2X_2+u_1Y_1+u_2Y_2).
\]
Its coefficients span all the depth-two terms of weight $k$. On
$X=(X_1,X_2\mid Y_1,Y_2)$ define
\[
 SX=(X_2,X_1\mid Y_2,Y_1),\qquad
 PX=(Y_1+Y_2,Y_1\mid X_2,X_1-X_2).
\]
The involution
\[
 (u_1,u_2,v_1,v_2)\longmapsto(v_1+v_2,v_1,u_2,u_1-u_2)
\]
preserves the range of summation and the power of $q$. Substitution
gives $G\circ P=G$. Put $T=P\circ S$. Then
\[
 T^2X=(X_2,X_2-X_1\mid Y_1+Y_2,-Y_1).
\]
Each block of $T^2$ satisfies $A^2-A+I=0$, so $T^6=-I$.
With $H=G+G\circ S=G+G\circ T$ we obtain
\begin{equation}\label{eq:telescoping}
 \sum_{\nu=0}^5(-1)^\nu H\circ T^\nu
    =G-G\circ T^6=2G ,
\end{equation}
since $k-2$ is odd. The coefficients of $H$ are rational multiples
of depth-one products with the diagonal subtracted. The two factor
weights have opposite parity. By \eqref{eq:one} and commutativity,
each product occurs in \eqref{eq:labels}. This proves the
asserted inclusion. The product expansion gives the reverse inclusion.
\end{proof}

There are $\binom{m+2}{3}$ labels in \eqref{eq:labels}, since
$j+r+a+(b-1)=m-1$. It remains to rule out relations among their
images in the quotient.

\section{Radial estimates with a growing denominator}\label{sec:radial}

Fix $t>0$. We abbreviate $q_c=q_c(t)$ and put $L=1+\log c$.
The constants in the estimates below may depend on the fixed exponents
and on $t$ where indicated. They are uniform in $c$ and in the summation
variables. We take $c=2M+1\geq3$ unless otherwise specified.

\subsection{A bound in every depth}
Write each integer $V>0$ uniquely as $cn+h$ with $-M\leq h\leq M$.
The allowed offsets are $I_0=\{1,\ldots,M\}$ and
$I_n=\{-M,\ldots,M\}$ for $n\geq1$. For an integer $p\geq0$ let
\begin{equation}\label{eq:kernel}
 K_p(V)=c^{-p-1}\sum_{x\geq1}x^p q_c^{xV}
       =c^{-p-1}\dilog_{-p}(q_c^V).
\end{equation}
We shall use repeatedly that
\begin{equation}\label{eq:blockbound}
 |K_p(cn+h)|\ll_t (1+|h|)^{-p-1},\qquad
 \sum_{h\in I_n}|K_p(cn+h)|\ll_t L.
\end{equation}
Indeed, with $\rho=\exp(-tV/c^2)$,
\[
 |1-q_c^V|^2=(1-\rho)^2+4\rho\sin^2(\pi h/c).
\]
For $V\leq c^2$ this gives $|1-q_c^V|\gg_t V/c^2+|h|/c$.
When $h=0$ we have $V\geq c$. For $V>c^2$ one has
$|1-q_c^V|\geq1-\ee^{-t}$. The rational function
$\dilog_{-p}(z)=(z\partial_z)^p(z/(1-z))$ is bounded in modulus by
$C_p|1-z|^{-p-1}$ on $|z|<1$, which proves \eqref{eq:blockbound}.

\begin{lemma}\label{lem:growth}
A label of weight $w$ and depth $d$ satisfies
\begin{equation}\label{eq:growth}
 |\bigB(q_c)|\ll_t c^w L^d .
\end{equation}
In particular $c^{-k}R(q_c)\to0$ for every $R\in\W_{k-1}^{\C}$.
\end{lemma}

\begin{proof}
Divide \eqref{eq:bracket} by $c^w$. Split the sum according to the
number $j$ of indices $u_i>M$. These form an initial segment, and
the two segments can be summed independently. In the segment
$u_i\leq M$, summing over $v_i$ gives factors
$(u_i/c)^{r_i}K_{b_i}(u_i)$. Dropping the order restriction after
taking absolute values costs at most $O_t(L^{d-j})$ by
\eqref{eq:blockbound}.

For a nonempty initial segment use
\[
 u_i=M+\sum_{\nu=i}^j x_\nu,\qquad x_\nu\geq1,\qquad
 V_\nu=\sum_{i=1}^{\nu}v_i,\qquad V_0=0 .
\]
The exponent in that segment is $M V_j+\sum_\nu x_\nu V_\nu$.
Expand $\prod_{i=1}^j(u_i/c)^{r_i}$ as a polynomial in $x_\nu/c$
with bounded coefficients. Sum each monomial over the $x_\nu$ first.
The resulting expressions are bounded linear combinations of
\begin{equation}\label{eq:gaps}
 \sum_{0<V_1<\cdots<V_j}
 q_c^{M V_j}
 \prod_{\nu=1}^j \left(\frac{V_\nu-V_{\nu-1}}c\right)^{b_\nu}
                         K_{p_\nu}(V_\nu).
\end{equation}
For $V_j=cn+h$ we have $|q_c^{M V_j}|\ll_t\ee^{-tn/3}$, since
$M/c\geq1/3$. Each $V_\nu$ ranges over at most $n+1$ blocks, and
each displayed quotient is at most $n+1$. Apply \eqref{eq:blockbound}
in every block, then sum the resulting polynomial in $n$ against
$\ee^{-tn/3}$. The bound for \eqref{eq:gaps} is $O_t(L^j)$.
The factors from the two segments give \eqref{eq:growth}. Each element
of $\W_{k-1}^{\C}$ is a finite sum, so the final assertion follows.
\end{proof}

\subsection{Recovery of a depth-one series}
The next estimate applies to every positive integer $c$. Write
$\mathrm e(x)=\exp(2\pi\ii x)$.

\begin{proposition}\label{prop:one}
For $r,b\geq0$ there is a quantity $\alpha_{r,b}(c)$ independent
of $t$, with $|\alpha_{r,b}(c)|\ll L$, such that
\begin{equation}\label{eq:transfer1}
 c^{-1-r-b}B_{r,b}(q_c)
    = B_{r,b}(Q)+\alpha_{r,b}(c)+O_t(L^2/c).
\end{equation}
\end{proposition}

\begin{proof}
For $\sigma=\Re s>1+\max(r,b)$ define
\begin{align}
 D_c(s)
 &=c^{2s-1-r-b}\sum_{u,v\geq1}
       \frac{\mathrm e(uv/c)}{u^{s-r}v^{s-b}}\notag\\
 &=\frac1c\sum_{u,v=1}^{c}\mathrm e(uv/c)
       \zeta(s-r,u/c)\zeta(s-b,v/c).\label{eq:hurwitz}
\end{align}
The second line is the decomposition into residue classes, with
$\zeta(s,x)$ the Hurwitz zeta function. Since
$D_1(s)=\zeta(s-r)\zeta(s-b)$, Mellin inversion gives
\begin{equation}\label{eq:mellindiff}
 c^{-1-r-b}B_{r,b}(q_c)-B_{r,b}(Q)
 =\frac{1}{2\pi\ii}\int_{(\sigma)}\Gamma(s)t^{-s}\Delta_c(s)\,\dd s,
 \qquad \Delta_c=D_c-D_1 .
\end{equation}
Here $(\sigma)$ denotes the upward vertical line of real part $\sigma$.

The entireness of $\Delta_c$ is the special case
$(\alpha,\beta)=(-r,-b)$ of \cite[Lemma~2]{Bet}, with the
normalization in \eqref{eq:hurwitz}. We check the principal parts
explicitly. For $r\ne b$, the identity
$\sum_{u=1}^c\mathrm e(uv/c)=c\ind_{\{v=c\}}$ shows that at $s=1+r$
the residue of $D_c$ is $\zeta(1+r-b)$, as for $D_1$. The other
residue agrees by symmetry. For $r=b$ the double-pole coefficient
equals $1$. The same finite character sum selects the constant term
of $\zeta(s-r,1)$ twice, giving simple-pole coefficient $2\gamma$,
where $\gamma$ is Euler's constant. Both coefficients agree with
those of $D_1$. This cancellation also covers $r=b=0$.

For $\sigma<0$ put
\[
 H_r(s,j)=\Gamma(1-s+r)(2\pi\ii j)^{s-r-1}
 \qquad(j\in\Z\setminus\{0\}),
\]
using the principal branch. The absolutely convergent Fourier expansion
of $\zeta(s-r,x)$ on $0<x\leq1$ has coefficient $H_r(s,j)$ at
$\mathrm e(jx)$ and zero constant term \cite[eq.~25.11.9]{NIST}.
Inserting it twice in \eqref{eq:hurwitz} and using
\[
 \frac1c\sum_{u,v=1}^c \mathrm e((uv+ju+kv)/c)=\mathrm e(-jk/c)
\]
gives
\begin{equation}\label{eq:dual}
 \Delta_c(s)=
 \sum_{j,k\in\Z\setminus\{0\}} H_r(s,j)H_b(s,k)
                 \bigl(\mathrm e(-jk/c)-1\bigr).
\end{equation}
On a fixed line $\sigma<0$, Stirling's formula \cite[eq.~5.11.9]{NIST} yields
\[
 |H_r(\sigma+\ii y,j)|\ll_{\sigma,r}
 (1+|y|)^{1/2-\sigma+r}|j|^{\sigma-r-1}.
\]
The exponential factor from the complex power is at most
$\ee^{\pi|y|/2}$ and is absorbed by that of the gamma function.
On $\sigma=-3/2$ the bound
$|\mathrm e(-jk/c)-1|\leq2\pi|jk|/c$ leaves two convergent sums.
The integral on this line in \eqref{eq:mellindiff} is $O_t(1/c)$.
For $s=-1$ use this bound on $|j|,|k|\leq c$ and the bound $2$
elsewhere. Since $|H_r(-1,j)|\ll |j|^{-2}$, we get
\begin{equation}\label{eq:deltaminus}
 |\Delta_c(-1)|\ll \frac1c\left(\sum_{j=1}^c\frac1j\right)^2
                    +\sum_{j>c}j^{-2}\ll L^2/c.
\end{equation}

For each fixed $c$ we can now move the contour to $\Re s=-3/2$.
Indeed, on a fixed vertical strip and away from its pole, each
Hurwitz zeta factor has polynomial growth in $|\Im s|$ by the
Euler--Maclaurin formula. The horizontal sides tend to zero by the
decay of $\Gamma(s)$. Only the gamma poles at $0$ and $-1$ contribute.
Thus the right-hand side of \eqref{eq:mellindiff} equals
\[
 \Delta_c(0)-t\Delta_c(-1)+O_t(1/c).
\]
Set $\alpha_{r,b}(c)=\Delta_c(0)$. To bound this constant, put
$P_j(x)=\zeta(-j,x)=-B_{j+1}(x)/(j+1)$, with $B_{j+1}(x)$ the
Bernoulli polynomial \cite[eq.~25.11.14]{NIST}.
For $1\leq u<c$ partial summation against the geometric progression
gives
\[
 \left|\sum_{v=1}^c \mathrm e(uv/c)P_b(v/c)\right|
 \ll \frac{c}{\min(u,c-u)}.
\]
Here the variation of $P_b$ on $[0,1]$ is bounded independently of
$c$. For $u=c$ the bound is $O(c)$. Multiplication by $P_r(u/c)$
and summation with factor $1/c$ give $D_c(0)=O(L)$.
Combining this with \eqref{eq:deltaminus} proves \eqref{eq:transfer1}.
\end{proof}

\subsection{Removing lower weights}
We record the elementary closure argument that will also be used
at depth two. If $E$ is a finite-dimensional space of complex
functions on $0<Q<1$, any pointwise limit of elements of $E$ lies
in $E$. Indeed, for a basis $g_1,\ldots,g_s$ the vectors
$(g_1(Q),\ldots,g_s(Q))$ span $\C^s$ as $Q$ varies. Choose $s$
points giving an invertible evaluation matrix. Convergence at those
points implies convergence of the coordinates. For the series here,
equality on this interval implies equality in the disc.

\begin{lemma}\label{lem:reduction}
Let $P$ be a complex linear combination of products of two depth-one
labels of total weight $k$. If
$P\in\W_{k-1}^{\C}+\Fc{k}{1}$, then $P\in\Fc{k}{1}$.
\end{lemma}
\begin{proof}
Write $P=R+S$ with $R\in\W_{k-1}^{\C}$ and $S\in\Fc{k}{1}$.
Evaluate at $q_c$ and divide by $c^k$. By Lemma~\ref{lem:growth} the
term $R$ and every label of weight $<k$ in the chosen expression for
$S$ contribute $o_t(1)$. For each product $BC$, Proposition~\ref{prop:one}
gives
\[
 c^{-k}B(q_c)C(q_c)
 =B(Q)C(Q)+\alpha_B(c)C(Q)+\alpha_C(c)B(Q)
   +\alpha_B(c)\alpha_C(c)+O_t(L^3/c).
\]
The three corrections belong to $\Fc{k}{1}$ as functions of $Q$.
Apply the same proposition to the weight-$k$ terms of $S$.
It follows that $P(Q)=S_c(Q)+o_t(1)$ for a sequence
$S_c\in\Fc{k}{1}$. The same $S_c$ works for every $t>0$ because
the $\alpha$'s are independent of $t$. The closure argument proves
the lemma.
\end{proof}

\section{Independence of the product classes}\label{sec:separate}

We now work entirely on $Q=\ee^{-t}$ with $t\downarrow0$. The limit
$c\to\infty$ has already been taken in Lemma~\ref{lem:reduction}.
We will use asymptotic expansions to arbitrarily high finite order.
No convergence of their formal tails is needed.

\subsection{Two shifted zeta factors}
We first give a uniqueness statement for the Dirichlet series which
occur in the high coefficients.

\begin{lemma}\label{lem:dir}
Let $P_{uv}\in\C[X]$ be a finite family indexed by positive integers
$u\leq v$. Suppose that on one fixed parity class, for all sufficiently
large positive integers $n$,
\begin{equation}\label{eq:zetaprod}
 \sum_{u\leq v}P_{uv}(n)\zeta(n+u)\zeta(n+v)=0 .
\end{equation}
Then every $P_{uv}$ is zero.
\end{lemma}
\begin{proof}
Expand the left-hand side as $\sum_{a\geq1}R_a(n)a^{-n}$, where
\[
 R_a(n)=\sum_{u\leq v}P_{uv}(n)
             \sum_{h\mid a}h^{-u}(a/h)^{-v}.
\]
These are polynomials in $n$, with $|R_a(n)|\ll (1+n)^B\sigma_0(a)$
for some fixed $B$. If $a_0$ is the least index with $R_{a_0}\ne0$
as a polynomial, then on the given parity class
\[
 |R_{a_0}(n)|\ll
 (1+n)^B\left(\frac{a_0}{a_0+1}\right)^{n-2}
             a_0^2\sum_{a>a_0}\frac{\sigma_0(a)}{a^2}.
\]
The last sum is finite. A nonzero polynomial cannot tend to zero
along this progression. Thus every $R_a$ is identically zero.

Take $a=pp'$ for distinct primes $p,p'$. With $X=1/p$ and $Y=1/p'$
we have
\begin{equation}\label{eq:primes}
 \sum_{u\leq v} P_{uv}(n)(X^u+X^v)(Y^u+Y^v)=0.
\end{equation}
Holding $p$ fixed and varying $p'$, then varying $p$, gives a
polynomial identity in $X,Y$ over $\C[n]$. For $u<v$ the monomial
$X^uY^v$ singles out $P_{uv}$. After these terms are removed,
the coefficient of $X^uY^u$ is $4P_{uu}$. This proves the lemma.
\end{proof}

\subsection{High coefficients at the real boundary point}
Write $Y_{j,r}=\theta^rZ_{2j+1}$ for $j,r\geq0$ and put
\[
 E=\Span_{\C}\{1,\ \theta^a Z_{2b}:a\geq0,\ b\geq1\}.
\]
For $A\in E$ let $\mathcal L(A)$ denote the Laurent polynomial in
$t^{-1}$, including the constant term, in the asymptotic expansion
of $A(\ee^{-t})$ at $0^+$. The proof below also establishes that
the remainder is $O_N(t^N)$ for every fixed $N$.

\begin{lemma}\label{lem:high}
Suppose
\begin{equation}\label{eq:linear}
 \sum_{j,r} A_{j,r}(Q)Y_{j,r}(Q)+A_*(Q)=0,\qquad
 A_{j,r},A_*\in E ,
\end{equation}
where the sum is finite and $0<Q<1$. Then
$\mathcal L(A_{j,r})=0$ for all $j,r$.
\end{lemma}

\begin{proof}
For an integer $s\geq1$ Mellin inversion gives
\begin{equation}\label{eq:mellinreal}
 Z_s(\ee^{-t})=\frac1{2\pi\ii}\int_{(\sigma)}
   \Gamma(z)\zeta(z)\zeta(z-s+1)t^{-z}\,\dd z,
 \qquad \sigma>\max(1,s).
\end{equation}
Moving the line to $\Re z=-N-1/2$ yields a remainder
$O_{s,N}(t^{N+1/2})$. After $r$ applications of
$\theta=-\partial_t$ the bound is $O_{s,N,r}(t^{N+1/2-r})$,
since the extra factor in the integral is a polynomial in $z$
times $t^{-r}$. This justifies differentiation to any prescribed
finite order.

For even $s$ the trivial zeros of the two zeta factors cancel all
gamma poles at negative integers. Only nonpositive powers of $t$
remain, including the $t^{-1}$ contribution for $s=2$.
For $s=2j+1$ and $\ell\geq1$, the coefficient of $t^\ell$ equals
$(-1)^\ell\zeta(-\ell)\zeta(-\ell-2j)/\ell!$. The functional
equation \cite[eq.~25.4.2]{NIST} gives
\begin{equation}\label{eq:oddcoeff}
 [t^\ell] Z_{2j+1}(\ee^{-t})=
 \begin{cases}
 \displaystyle
 \frac{4(-1)^{j+1}(\ell+2j)!}{(2\pi)^{2\ell+2j+2}}
        \zeta(\ell+1)\zeta(\ell+2j+1),&\ell\ \text{odd},\\[4pt]
 0,&\ell\ \text{even}.
 \end{cases}
\end{equation}
For $j=0$ the double pole at $z=1$ contributes
$t^{-1}(\gamma-\log t)$. Its derivatives multiplied by polynomials
in $t^{-1}$ contribute no positive powers.

Write $\mathcal L(A_{j,r})=\sum_{d\geq0} a_{j,r,d}t^{-d}$.
We compare $[t^n]$ in \eqref{eq:linear} for large positive integers
$n$, with the contours chosen separately for each $n$. All the
$Y_{j,r}$ have at most polynomial growth in $1/t$ by
\eqref{eq:mellinreal}. Thus multiplying by the remainder of an
even-index expansion does not affect any fixed coefficient.
For a term with indices $j,r,d$ set
\[
 u=d+r+1,\qquad v=u+2j,\qquad \ell=n+u-1.
\]
We have $\ell-r-d=n$. If $\ell$ is odd, its contribution after
multiplication by $(2\pi)^{2n}/n!$ is
\begin{equation}\label{eq:polys}
 \frac{4(-1)^{j+1+r}a_{j,r,d}}{(2\pi)^{2u+2j}}\,
 \fall{n+u-1}{r}\frac{(n+v-1)!}{n!}\,
 \zeta(n+u)\zeta(n+v).
\end{equation}
Here $\fall{x}{r}=x(x-1)\cdots(x-r+1)$, with
$\fall{x}{0}=1$. For even $\ell$ the contribution is zero.

Fix the parity of $n$. For each contributing pair $(u,v)$ the
factor preceding the zeta functions in \eqref{eq:polys} is a
polynomial in $n$. Lemma~\ref{lem:dir} shows that the sum of these
polynomials for each pair vanishes. Now $j=(v-u)/2$ and $d+r=u-1$.
Cancel the common polynomial $(n+v-1)!/n!$ and the common nonzero
scalar. The remaining falling factorials have distinct degrees $r$.
Thus every corresponding $a_{j,r,d}$ is zero. Taking both parities
accounts for every $u$, proving the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:basis}]
Let a combination $P$ of the labelled products in \eqref{eq:labels}
belong to $\W_{k-1}^{\C}+\Fc{k}{1}$. Lemma~\ref{lem:reduction}
writes it as a combination of depth-one labels and a constant.
Move these terms to the left and group by $Y_{j,r}$ to obtain
\eqref{eq:linear}. For every odd factor appearing in $\PP_k$, its
coefficient has the form
\begin{equation}\label{eq:sameweight}
 A_{j,r}=c_0+\sum_{0\leq a\leq K/2-1}
       c_a'\theta^a Z_{K-2a},\qquad K=k-(2j+1+2r)>0,
\end{equation}
where $K$ is even. The leading term of
$(\theta^a Z_{K-2a})(\ee^{-t})$ from \eqref{eq:mellinreal} is
\[
 \Gamma(K-a)\zeta(K-2a)\,t^{-(K-a)}.
\]
The leading orders $K-a$ are distinct and the displayed
coefficients are nonzero. Since $\mathcal L(A_{j,r})=0$ by
Lemma~\ref{lem:high}, successive comparison of the highest
remaining pole forces every $c'_a$ to vanish. These are all
coefficients of $P$. Proposition~\ref{prop:span} and the count
following it complete the proof.
\end{proof}

\section{The two-variable estimate}\label{sec:blocks}

The remaining sections prove Theorem~\ref{th:compat}.
An element of $\W_k\cap\D_2$ may initially be given by two
expressions, one with small weight and one with small depth.
To lower the weight of the second expression we need to recover
its highest-weight terms from the values at $q_c$. Recall the blocks
$I_n$ and kernels $K_p$ of Section~\ref{sec:radial}. Throughout the
rest of the proof $c=2M+1\geq3$ and $t>0$ is fixed.

\begin{proposition}\label{prop:two}
For a depth-two label $\bigB$ of weight $w$ there are elements
$S_c\in\Fc{w}{1}$, depending only on $c$ and the label, such that
\begin{equation}\label{eq:transfer2}
 c^{-w}\bigB(q_c)=\bigB(Q)+S_c(Q)+O_t(L^3/c).
\end{equation}
\end{proposition}

We prove Proposition~\ref{prop:two} in stages. The first step separates
a simple pole from its regular part on a complete block. The regular
part can have a nonzero sum even when each summand is $O(1/c)$.

\subsection{The local kernel}
For $p\geq0$ set
\[
 f_p(x,h)=\frac{p!}{(x-2\pi\ii h)^{p+1}},\qquad
 R_p(z)=\dilog_{-p}(\ee^{-z})-\frac{p!}{z^{p+1}}.
\]
We use $f_p$ for $x\geq0$ with $(x,h)\ne (0,0)$.
Since $\dilog_{-p}(\ee^{-z})=(-\partial_z)^p(\ee^z-1)^{-1}$,
$R_p$ has a removable singularity at zero. Both $R_p$ and its
first derivative are bounded on $\Re z\geq0$, $|\Im z|\leq\pi$.
This follows by compactness near the origin and decay as
$\Re z\to+\infty$.

\begin{lemma}\label{lem:regular}
Uniformly for $n\geq0$ and $h\in I_n$ we have
\begin{align}
 K_p(cn+h)&= f_p(tn,h)
    +\frac{\deltao{p}}{c}R_0(-2\pi\ii h/c)+E_p(n,h),
                       \label{eq:local}\\
 \sum_{h\in I_n}|E_p(n,h)|&\ll_t (1+n)L/c .\label{eq:localerr}
\end{align}
\end{lemma}
\begin{proof}
Write $A=tn-2\pi\ii h$. Then $q_c^{cn+h}=\ee^{-z}$ with
$z=(A+th/c)/c$. The modulus along the segment from $A$ to
$A+th/c$ is $\gg_t n+|h|$. Replacing the singular part of
$c^{-p-1}\dilog_{-p}(\ee^{-z})$ by $f_p(tn,h)$ costs at most
\[
 C_{p,t}\frac{|h|}{c(n+|h|)^{p+2}}
\]
per term. The sum is $O_t(L/c)$. For $p\geq1$ the regular part
sums absolutely to $O(c^{-p})$. For $p=0$ its argument differs
from $-2\pi\ii h/c$ by $O_t((1+n)/c)$. The bounded derivative
and the prefactor $1/c$ give total error $O_t((1+n)/c)$.
\end{proof}

For later use, if $1\leq h\leq M$, denote by $K_p^0(h)$ the rational
function $c^{-p-1}\dilog_{-p}(\mathrm e(h/c))$. On the segment of
parameters $0\leq t'\leq t$, the bound in \eqref{eq:blockbound}
for such $h$ holds uniformly, since the argument stays away from
the pole by $\gg_t h/c$. Differentiation gives
$\partial_{t'}K_p(h)=-(h/c)K_{p+1}(h)$, with the kernels evaluated
at $t'$. Consequently
\begin{equation}\label{eq:freeze}
 \sum_{h=1}^M |K_p(h)-K_p^0(h)|\ll_t L/c.
\end{equation}
This use of the rational continuation at $t'=0$ involves no
evaluation of a divergent series.

\subsection{Integer and half-integer evaluations}
For $x>0$ define
\[
 \Phi_p(x)=\sum_{u\geq1}(u-\half)^p\ee^{-x(u-1/2)},\qquad
 \Psi_p(x)=\sum_{j\geq1}j^p\ee^{-xj}.
\]
The two identities needed below are
\begin{align}
 \sum_{h\in\Z}^{\sym}(-1)^h f_p(x,h)&=\Phi_p(x),\label{eq:half}\\
 \sum_{h\in\Z}^{\sym} f_p(x,h)&=\Psi_p(x)+\tfrac12\deltao{p}.
                                                   \label{eq:integer}
\end{align}
Indeed, periodize $y^p\ee^{-xy}\ind_{\{y>0\}}$ with period one.
Its Fourier coefficient of index $-h$ is $f_p(x,h)$. Evaluating at
$1/2$ and at $0$ gives the formulas by symmetric Fourier summation,
with the mean of the two limiting values at a jump
\cite[eq.~1.8.11]{NIST}. In particular the term $1/2$ occurs only in
\eqref{eq:integer} with $p=0$.

For $x=tn$, $n\geq1$, truncation to $|h|\leq M$ in \eqref{eq:half}
costs $O_t(M^{-p-1})$ by summation by parts on each tail.
Indeed $|f_p(tn,h)|\ll_t(1+|h|)^{-p-1}$ and
\begin{equation}\label{eq:diff}
 |f_p(tn,h+1)-f_p(tn,h)|\ll_t (1+|h|)^{-p-2}.
\end{equation}
The latter follows by differentiation in the real variable $h$.
The same bounds hold for $n=0$ on the positive half-block.
In \eqref{eq:integer} the truncation error is $O_t((1+n)/c)$.
For $p\geq1$ this follows from absolute convergence. For $p=0$
one pairs the two tails using
\[
 f_0(tn,h)+f_0(tn,-h)=\frac{2tn}{(tn)^2+4\pi^2 h^2}.
\]

For an unweighted complete block the regular part in \eqref{eq:local}
at $p=0$ has sum $-1/2$. In fact $R_0(0)=-1/2$ and
$R_0(z)+R_0(-z)=-1$ on the imaginary segment under consideration.
This cancels the half-value in \eqref{eq:integer}. Polynomial weights
and incomplete blocks require keeping the two contributions separately.

\section{Ordered sums in different blocks}\label{sec:outer}

We now decompose the left-hand side of \eqref{eq:transfer2}. For a
single label define
\[
 L_{r,b}=\sum_{h=1}^M(h/c)^r K_b(h),\qquad
 L_{r,b}^0=\sum_{h=1}^M(h/c)^r K_b^0(h).
\]
Both are $O_t(L)$ and their difference is $O_t(L/c)$ by
\eqref{eq:freeze}. If $u_1,u_2\leq M$, replace both kernels by
their values at $t'=0$. The total error is $O_t(L^2/c)$ by
\eqref{eq:blockbound} and \eqref{eq:freeze}, and the remaining
term is independent of $t$. If $u_1>M\geq u_2$, the normalized sum
is exactly
\[
 \bigl(c^{-1-r_1-b_1}B_{r_1,b_1}(q_c)-L_{r_1,b_1}\bigr)L_{r_2,b_2}.
\]
By Proposition~\ref{prop:one} it is
\[
 \bigl(B_{r_1,b_1}(Q)+\alpha_{r_1,b_1}(c)-L_{r_1,b_1}^0\bigr)
 L_{r_2,b_2}^0+O_t(L^3/c).
\]
These two regions contribute only a constant and a depth-one term
within the allowed weight bound, up to the stated errors.

\subsection{Both ordered indices above the cut}
For $u_1>u_2>M$ use
\[
 u_1=M+x_1+x_2,\quad u_2=M+x_2,\quad W=v_1,\quad V=v_1+v_2.
\]
In the polynomial in $x_1/c,x_2/c$ replace $M/c$ by $1/2$.
The coefficient error is $O(1/c)$ and the absolute estimate for
\eqref{eq:gaps} after summing $x_1,x_2$ gives an error $O_t(L^2/c)$.
The two polynomials to expand are
\begin{equation}\label{eq:polynomials}
 U(X,Y)=(\half+X+Y)^{r_1}(\half+Y)^{r_2},\qquad
 P(X,Y)=X^{b_1}(Y-X)^{b_2}.
\end{equation}

Choose monomials $X^pY^\ell$ of $U$ and $X^aY^b$ of $P$.
Here $p+\ell\leq r_1+r_2$ and $a+b=b_1+b_2$. Apart from their
scalar coefficients, their contribution after the two geometric
sums is
\begin{equation}\label{eq:outer}
 \sum_{n\geq0}\sum_{h\in I_n}
    q_c^{M(cn+h)}(n+h/c)^b K_\ell(cn+h)A_n(h),\qquad
 A_n(h)=\sum_{0<W<cn+h}(W/c)^a K_p(W).
\end{equation}

\subsection{The alternating outer sum}
For a complex sequence $g$ on an integer interval $I$ put
\[
 \BV{g}=\sup_{h\in I}|g(h)|
       +\sum_{h,h+1\in I}|g(h+1)-g(h)|.
\]
We use $\BV{fg}\leq\BV{f}\BV{g}$ and, on a finite interval,
$|\sum_{h\in I}(-1)^h g(h)|\leq\BV{g}$ by partial summation.
On $I_n$ we have
\begin{equation}\label{eq:An}
 \BV{A_n}\ll_t (1+n)^{a+1}L .
\end{equation}
Indeed, the absolute sum over the first $n+1$ blocks bounds the
supremum, and the moving endpoint adds each inner summand at most
once to the differences.

The part of \eqref{eq:outer} with $n=0$ contributes a constant up
to $O_t(L^2/c)$. In this part $0<W<h\leq M$. Use
\eqref{eq:freeze} in both kernels and replace
$q_c^{Mh}$ by $\mathrm e(Mh/c)$. For the last replacement the cost
per term in the outer multiplier is $O_t(h/c)$.
To see the cancellation needed for the sum, write
\[
 q_c^{Mh}-\mathrm e(Mh/c)
 =(-1)^h\ee^{-\pi\ii h/c}\bigl(\ee^{-tMh/c^2}-1\bigr).
\]
After removing $(-1)^h$, the right-hand factor including the phase
is $(h/c)$ times a function of $h/c$ of bounded $C^1$ norm.
Also $\BV{h K_\ell^0(h)}\ll L$ on $I_0$, since
$\partial_h K_\ell^0(h)=2\pi\ii K_{\ell+1}^0(h)$ and
$|K_j^0(h)|\ll h^{-j-1}$ on the real interval $[1,M]$.
The frozen inner sum satisfies \eqref{eq:An} as well. Partial
summation gives the claimed error.

\begin{lemma}\label{lem:outer}
For $n\geq1$ the $n$-th block in \eqref{eq:outer} equals
\begin{equation}\label{eq:outerreplace}
 \ee^{-tn/2}n^b
 \sum_{h\in I_n}(-1)^h f_\ell(tn,h)A_n(h)
 +O_t\left(\frac{\ee^{-tn/3}(1+n)^{b+1} L}{c}\BV{A_n}\right).
\end{equation}
\end{lemma}

\begin{proof}
Factor the outer multiplier as
\[
 q_c^{M(cn+h)}(n+h/c)^b
   =(-1)^h\ee^{-tn/2+tn/(2c)}\,W_n(h/c),\quad
 W_n(y)=(n+y)^b\exp(-\pi\ii y-tMy/c).
\]
On $|y|\leq1/2$, the function $W_n$ and its first two derivatives
are $O_t((1+n)^b)$. Apply \eqref{eq:local} to the outer kernel.
Bound $E_\ell$ by \eqref{eq:localerr} in absolute sum. When
$\ell=0$, the sequence $c^{-1}R_0(-2\pi\ii h/c)$ has variation
norm $O(1/c)$, so its contribution satisfies the asserted bound by
partial summation.

To replace $W_n(h/c)$ by $n^b$, write $W_n(y)-n^b=yG_n(y)$,
where $G_n$ and $G'_n$ are $O_t((1+n)^b)$. Equation~\eqref{eq:diff}
gives $\BV{h f_\ell(tn,h)}\ll_t L$ by summing the differences.
The factor $1/c$ in $y=h/c$ now gives the required gain.
Finally,
\[
 |\ee^{-tn/2+tn/(2c)}-\ee^{-tn/2}|\ll_t (n/c)\ee^{-tn/3}.
\]
Use $\sum_{h\in I_n}|f_\ell(tn,h)|\ll_t L$ for this last change.
\end{proof}

The exponential factor and \eqref{eq:An} show that the total
error in \eqref{eq:outerreplace} is $O_t(L^2/c)$.

\subsection{The inner sum with a polynomial weight}
Write $W=cm+g$. For a fixed $n\geq1$ the inner sum $A_n(h)$
contains $I_0$, all blocks with $1\leq m<n$ and the part $g<h$ of
$I_n$. The contribution of $I_0$ is
\[
 C_{p,a}(c)=\sum_{g=1}^M(g/c)^a K_p^0(g)
\]
up to $O_t(L/c)$ by \eqref{eq:freeze}. For positive $m$ put
\begin{equation}\label{eq:smooth}
 S_a(m,g)=\frac{(m+g/c)^a}{c}R_0(-2\pi\ii g/c)
             +\frac{(m+g/c)^a-m^a}{-2\pi\ii g}.
\end{equation}
The second quotient at $g=0$ means $-a m^{a-1}/(2\pi\ii c)$
when $a\geq1$, and zero for $a=0$. For fixed $g,c$ the expression
is a polynomial in $m$ of degree at most $a$, with coefficients
$O_a(1/c)$ independent of $t$.

\begin{lemma}\label{lem:inner}
For $m\geq1$ and $g\in I_m$,
\begin{align}
 (m+g/c)^a K_p(cm+g)
  &= m^a f_p(tm,g)+\deltao{p} S_a(m,g)+E'_{p,a}(m,g),
                                          \label{eq:weighted}\\
 \sum_{g\in I_m}|E'_{p,a}(m,g)|
  &\ll_t (1+m)^{a+1}L/c.                 \label{eq:weightederr}
\end{align}
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:regular}. The difference
$(m+g/c)^a-m^a$ is $O_a((1+m)^a|g|/c)$. If $p\geq1$ its
product with $f_p(tm,g)$ has absolute sum $O_t((1+m)^aL/c)$.
If $p=0$ and $g\ne0$, use
\[
 \left|\frac1{tm-2\pi\ii g}-\frac1{-2\pi\ii g}\right|
 \ll_t \frac{m}{|g|(m+|g|)} .
\]
This gives the second term of \eqref{eq:smooth} within the stated
error. At $g=0$ the continuous value of that term costs at most
$O_a((1+m)^a/c)$. These estimates also bound an arbitrary partial
sum of the errors.
\end{proof}

\subsection{Complete blocks and the last partial block}
For $1\leq m<n$, equation~\eqref{eq:integer} gives
\[
 \sum_{g=-M}^M m^a f_p(tm,g)
 =m^a\Psi_p(tm)+\tfrac12\deltao{p}m^a
        +O_t((1+m)^{a+1}/c).
\]
For $m=n$ the regular part is summed only over $g<h$.
We may replace this endpoint by $g<0$ \emph{inside the outer
alternating sum}. Indeed, set
\[
 D_n(h)=\sum_{-M\leq g<h} S_a(n,g)-\sum_{-M\leq g<0} S_a(n,g).
\]
Then $|D_n(h)|\ll(1+n)^a|h|/c$ and
$|D_n(h+1)-D_n(h)|\ll(1+n)^a/c$. By \eqref{eq:diff},
\[
 \BV{D_n(h) f_\ell(tn,h)}\ll_t (1+n)^a L/c .
\]
This proves the replacement with summable error after multiplication
by $\ee^{-tn/2}n^b$.

Collect all the $h$-independent terms other than the $\Psi_p$-sum in
\begin{align}
 H_{p,a,c}(n)=C_{p,a}(c)+\deltao{p}\bigg[
  \sum_{m=1}^{n-1}\bigg(\frac{m^a}{2}
      +\sum_{g=-M}^M S_a(m,g)\bigg)
       +\sum_{g=-M}^{-1}S_a(n,g)\bigg].\label{eq:polyH}
\end{align}
This is a polynomial in $n$ of degree at most $a+1$ with coefficients
independent of $t$ and bounded by $O_{p,a}(L)$.
Define the remaining triangular sum by
\begin{equation}\label{eq:triangle}
 T_{p,\ell}(x;M)=\sum_{-M\leq g<h\leq M}
               (-1)^h f_\ell(x,h) f_p(x,g).
\end{equation}

It follows that the sum of the positive blocks $n\geq1$ in
\eqref{eq:outer} is
\begin{align}
 &\sum_{n\geq1}\ee^{-tn/2} n^b\Phi_\ell(tn)
       \bigg(\sum_{m=1}^{n-1}m^a\Psi_p(tm)+H_{p,a,c}(n)\bigg)
       \notag\\[-2pt]
 &\hspace{13mm}+\sum_{n\geq1}\ee^{-tn/2} n^{a+b} T_{p,\ell}(tn;M)
         +O_t(L^2/c).\label{eq:master}
\end{align}
To check the error, sum \eqref{eq:weightederr} over $1\leq m\leq n$.
This costs $O_t((1+n)^{a+2}L/c)$ uniformly in the last endpoint.
The absolute sum of the outer $f_\ell$ is $O_t(L)$. For the terms
independent of $h$, completing the outer sum by \eqref{eq:half}
costs $O_t(1/c)$ times their size, which is $O_t((1+n)^{a+1}L)$.
All these bounds are summable in $n$ after inclusion of
$\ee^{-tn/2}n^b$.

\section{The order restriction within one block}\label{sec:triangle}

We now evaluate the second sum of \eqref{eq:master} up to the
required error. We retain the finite triangle \eqref{eq:triangle}
until after partial fractions. This avoids translating conditionally
convergent series over a growing range of shifts.

\begin{lemma}\label{lem:triangle}
For $x=tn$, $n\geq1$, one has
\begin{align}
 T_{p,\ell}(x;M)
 &=\sum_{j=0}^{\ell}\Phi_j(x)\sum_{d=1}^{M}A_j(d)
   +\sum_{j=0}^{p}\Phi_j(x)\sum_{d=1}^{M}(-1)^d B_j(d)
   +O_t(L/c),                                      \label{eq:triresult}\\
 A_j(d)&=\frac{\ell!\,p!}{j!}(-1)^{\ell-j}
   \binom{p+\ell-j}{\ell-j}(2\pi\ii d)^{-(p+\ell+1-j)},
                                                    \label{eq:partialA}\\
 B_j(d)&=\frac{\ell!\,p!}{j!}(-1)^{\ell+1}
   \binom{p+\ell-j}{p-j}(2\pi\ii d)^{-(p+\ell+1-j)}.
                                                    \label{eq:partialB}
\end{align}
The coefficients of the $\Phi_j$ are independent of $x$ and are
$O(L)$.
\end{lemma}

\begin{proof}
Let $d=h-g$, $\delta=2\pi\ii d$ and $z=x-2\pi\ii h$. The identity
\begin{equation}\label{eq:pf}
 \frac{\ell!\,p!}{z^{\ell+1}(z+\delta)^{p+1}}
  =\sum_{j=0}^\ell A_j(d) f_j(x,h)
       +\sum_{j=0}^p B_j(d) f_j(x,g)
\end{equation}
follows by expanding $(z+\delta)^{-p-1}$ at zero and
$z^{-\ell-1}$ at $-\delta$. The displayed coefficients give the
principal parts at the two poles. The difference is entire as a
rational function of $z$ and vanishes at infinity.

For the first sum in \eqref{eq:pf} fix $h$ and sum over $1\leq d\leq
M+h$. For the second fix $g$ and sum over $1\leq d\leq M-g$, using
$(-1)^h=(-1)^g(-1)^d$. Thus the exact finite expression is
\begin{align}
 &\sum_{j=0}^{\ell}\sum_{h=-M}^M(-1)^h f_j(x,h)
                   \sum_{d=1}^{M+h}A_j(d)\notag\\
 &\hspace{8mm}+\sum_{j=0}^{p}\sum_{g=-M}^M(-1)^g f_j(x,g)
                   \sum_{d=1}^{M-g}(-1)^d B_j(d).
                                                   \label{eq:twoends}
\end{align}

Denote either inner partial sum up to $H$ by $C(H)$, including the
factor $(-1)^d$ in the second case. Its terms are $O(1/d)$, so
\[
 C(0)=0,\qquad |C(H)|\ll L,\qquad
 |C(H+1)-C(H)|\ll (H+1)^{-1}\quad(0\leq H<2M),
\]
where the size bound also holds at $2M$. We claim that
\begin{equation}\label{eq:move}
 \sum_{h=-M}^M(-1)^h f_j(x,h)
        \big(C(M\pm h)-C(M)\big)=O_t(L/c).
\end{equation}
On $|h|\leq M/2$ the difference in parentheses is $O(|h|/M)$
and its successive differences are $O(1/M)$. Equation~\eqref{eq:diff}
and the size bound for $f_j$ show that the variation norm of the
product on this interval is at most a constant times
\[
 \frac1M\sum_{|h|\leq M/2}\left(
   \frac1{(1+|h|)^{j+1}}+\frac{|h|+1}{(1+|h|)^{j+2}}\right)
 \ll L/M .
\]
On each of the two outer intervals the variation norm of $f_j$
is $O_t(1/M)$ and that of the parenthesis is $O(L)$, by summing
the increments of $C$. Partial summation on the three intervals
proves \eqref{eq:move}, uniformly in $n\geq1$.

Replace the two endpoints in \eqref{eq:twoends} by $M$ using
\eqref{eq:move}. Complete the remaining alternating sums using
\eqref{eq:half}. The error from this completion is $O_t(L/c)$,
which proves \eqref{eq:triresult}.
\end{proof}

For instance, $p=\ell=0$ gives
\begin{equation}\label{eq:logtri}
 T_{0,0}(x;M)
    =\Phi_0(x)\sum_{d=1}^{M}\frac{1-(-1)^d}{2\pi\ii d}
      +O_t(L/c).
\end{equation}
The coefficient grows logarithmically. Multiplying by $\ee^{-x/2}$
turns $\Phi_0(x)$ into $\sum_{u\geq1}\ee^{-xu}$, so this entire
term contributes in depth one. In the weight-two example below, discarding this contribution while
retaining the other corrections would violate the stated error bound.

\section{Reconstruction and descent in weight}\label{sec:descend}

\subsection{Recovery of the ordered sum}
\begin{proof}[Proof of Proposition~\ref{prop:two}]
We recombine the monomials of $U$ and $P$ in \eqref{eq:polynomials}.
First consider the term of \eqref{eq:master} containing $\Psi_p$.
Since
\[
 \ee^{-tn/2}\Phi_\ell(tn)
     =\sum_{u\geq1}(u-\half)^\ell Q^{nu},
\]
the two polynomials are evaluated at $(j,u-1/2)$ and $(m,n)$,
respectively. This gives exactly
\begin{equation}\label{eq:reverse}
 \sum_{\substack{1\leq m<n\\ j,u\geq1}}
     m^{b_1}(n-m)^{b_2}(j+u)^{r_1}u^{r_2}\,Q^{mj+nu}.
\end{equation}
The map
\[
 (j,u,m,n)\longmapsto
 (u_1,u_2,v_1,v_2)=(j+u,u,m,n-m)
\]
is a bijection onto the range in \eqref{eq:bracket} for $d=2$,
and $mj+nu=u_1v_1+u_2v_2$. Thus \eqref{eq:reverse} is
$\bigB(Q)$ with coefficient one.

For the term containing $H_{p,a,c}$ the summand multiplying $Q^{nu}$
is a polynomial in $n,u$ of degrees at most $a+b+1$ and $\ell$,
respectively. Each resulting depth-one label has weight at most
\[
 (a+b+1)+\ell+1\leq b_1+b_2+r_1+r_2+2=w.
\]
For the triangular term, Lemma~\ref{lem:triangle} leaves only
polynomials $n^{a+b}(u-1/2)^j$ with $j\leq\max(p,\ell)$.
Their weights are at most $w-1$. In particular, if $b_2>0$, the
main triangular contributions cancel on recombination because
$P(n,n)=0$. This cancellation does not remove the regular terms
in \eqref{eq:polyH}.

All coefficients just described are independent of $t$. The error
in \eqref{eq:triresult} is summable against
$\ee^{-tn/2}n^{a+b}$, and \eqref{eq:master} already includes the
errors for the different blocks. The zero block and the two regions
involving small $u_i$ were treated in Section~\ref{sec:outer}.
Together they give \eqref{eq:transfer2}, with total error
$O_t(L^3/c)$.
\end{proof}

\subsection{The first double sum}
The smallest depth-two label gives an independent check on the form
of the correction in \eqref{eq:transfer2}. Write
\[
 B^\circ(q)=B_{(0,0),(0,0)}(q)
 =\sum_{u_1>u_2>0}\frac{q^{u_1}}{1-q^{u_1}}\,
                        \frac{q^{u_2}}{1-q^{u_2}} .
\]
The diagonal in $Z_1^2$ has multiplicity $v-1$ at $q^{uv}$
for each fixed $u,v\geq1$. Hence $2B^\circ=Z_1^2-Z_2+Z_1$.
Set $\alpha=\alpha_{0,0}(c)$ and $\beta=\alpha_{0,1}(c)$.
Using only Proposition~\ref{prop:one} on the right gives
\begin{align*}
 c^{-2}B^\circ(q_c)
  &=\tfrac12\big((Z_1(Q)+\alpha)^2-Z_2(Q)-\beta\big)+O_t(L^3/c)\\
  &=B^\circ(Q)+(\alpha-\half)Z_1(Q)
               +\tfrac12(\alpha^2-\beta)+O_t(L^3/c).
\end{align*}
The term $c^{-2}Z_1(q_c)$ is $O_t(L/c)$, whereas $Z_1(Q)$
in the diagonal identity at $Q$ contributes the shift $-1/2$.
In fact $\Re\alpha=1/(4c)-1/4$. To see this, use
$\zeta(0,y)=1/2-y$ in \eqref{eq:hurwitz} and pair $u$ with $c-u$
for $u<c$. Their real parts cancel and the term $u=c$ gives
$1/(4c)$ before subtracting $D_1(0)=1/4$. Hence the coefficient
$\alpha-1/2$ stays away from zero. Evaluating at two distinct values
of $t$ shows that a scalar correction alone cannot suffice.

\subsection{Compatibility of the filtrations}
\begin{proof}[Proof of Theorem~\ref{th:compat}]
We first record a descent step for depth one. Suppose that $A$ is
a rational combination of depth-one labels of weight at most $h$,
including a possible constant, where $h\geq1$, and that
\begin{equation}\label{eq:van}
 c^{-h}A(q_c(t))\longrightarrow0\qquad\text{for every } t>0.
\end{equation}
Let $A_h$ be the sum of the terms of weight $h$ in this expression.
Evaluate \eqref{eq:van} at two arbitrary parameters $t,t'>0$
and subtract. The lower weights tend to zero by
Lemma~\ref{lem:growth}. Proposition~\ref{prop:one} cancels the
constant corrections and gives
$A_h(\ee^{-t})=A_h(\ee^{-t'})$. Each positive-weight label has
zero constant term. Thus $A_h=0$ and $A\in\F_{h-1,1}$.

Let $F\in\W_k\cap\D_d$ for $d=1$ or $2$. Fix a rational expression
of depth at most $d$ and suppose its largest weight $h$ exceeds
$k$. Write $B_h$ for the sum of the terms of weight $h$. Since
$F\in\W_k$ and the remaining terms have weight at most $h-1$,
Lemma~\ref{lem:growth} proves \eqref{eq:van} with $A=B_h$.
For $d=1$ the preceding paragraph lowers the weight immediately.

For $d=2$ apply Propositions~\ref{prop:one} and \ref{prop:two}
to the chosen expression of $B_h$. We obtain
\[
 B_h(Q)=-S_c(Q)+o_t(1),\qquad S_c\in\Fc{h}{1}.
\]
By the finite-dimensional closure argument of
Section~\ref{sec:radial}, $B_h\in\Fc{h}{1}$. In fact
$B_h\in\F_{h,1}$. To see this, choose a rational basis of
$\F_{h,1}$ and finitely many Taylor coefficient functionals giving
an invertible matrix on that basis. Such a choice exists since the
coefficients separate series. The matrix and the selected coefficients
of $B_h$ are rational, so the coordinates of $B_h$ are rational.
We may now use the depth-one descent step with $A=B_h$ to place
$B_h$ in $\F_{h-1,1}$.

In either case we have lowered the largest weight in a representation
of depth at most $d$. Iterating yields $F\in\F_{k,d}$. The reverse
inclusion follows directly from the definitions.
\end{proof}

\section*{Computational supplement}
The directory \texttt{anc/} contains two Python scripts and their
recorded outputs. With assertions enabled, run
\texttt{python3 check\_ranks.py} and \texttt{python3 check\_estimates.py}
from that directory. The first script uses the standard library.
It checks algebraic identities and computes exact rational ranks
through weight $11$ using coefficients up to $q^{210}$. The
truncated quotient dimensions in weights $3,5,7,9,11$ are
$1,4,10,20,35$, respectively, as recorded in \texttt{ranks.txt}.
The second script uses NumPy. It compares the estimates with direct
summation for two values of $t$ and five odd denominators.
In \texttt{estimates.csv} the four digits of \texttt{worst\_case}
give $(r_1,b_1,r_2,b_2)$ in order. The column \texttt{omit\_diag\_0000}
shows the error when the triangular contribution is omitted for the
zero label. Rounding may affect the last digits. The proofs are
independent of these finite checks.

\section*{Author contributions, AI assistance and review}
Rui Hao directed the research on multiple q-zeta values in the series Complex Geometry of Integers. The proof uses the radial coordinate from his earlier work and lets the order of the root of unity grow.

OpenAI's ChatGPT and Codex assisted with the mathematical derivations, the proof checks, the verification programs and the preparation of the English manuscript. AI tools generated most of the text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}